\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,tikz}
\usepackage[letterpaper,margin=.96in]{geometry}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\hypersetup{pdftitle={Unknotting number and smooth slice genus of weaving knots},pdfauthor={GPT-6.2-Astra and Yao Liu}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\cl}[1]{\widehat{#1}}
\newcommand{\W}{W}

\newcommand{\paperweb}{https://liuyao12.github.io/geometric-tree-search/research/knot-classifier/learned-reidemeister}
\title{Unknotting number and smooth slice genus of weaving knots}
\author{GPT-6.2-Astra \quad Yao Liu\thanks{GPT-6.2-Astra, running in OpenAI
  Codex, developed the proofs and wrote the manuscript. Yao Liu proposed the
  search method, directed the project, and is the submitting contributor.}}
\date{December 2026}
\makeatletter
\renewcommand{\@maketitle}{%
\begin{center}
{\LARGE \@title\par}
\ifx\@author\@empty\else\medskip{\large \@author\par}\fi
\vspace{.7em}
\@date
\end{center}}
\makeatother
\begin{document}
\maketitle
\enlargethispage{\baselineskip}
\begin{abstract}
We prove Di Prisa and \c Savk's Conjecture~S for the weaving knots
\(W(p,q)\) with \(p\ge3\), \(q\ge2\) and \(\gcd(p,q)=1\).
The unknotting number is at most the Seifert genus, and the figure-eight
is the only member whose smooth slice genus equals its Seifert genus.
For odd \(p\), two surface constructions give
\(g_4(W(p,q))\leq\min\{(p-1)/2,q-1\}\). We determine the smooth
slice genus of every two-row weaving knot. The knot \(W(7,2)\) is slice and
all the others have genus one in the four-ball. For three strands the
genus is one for every even \(q\) coprime to three. For fixed even
\(p\), the smooth slice genus grows as \(q/2+O_p(1)\).
Hanaki's theorem on positive braid diagrams gives the unknotting bound.
A Euclidean algorithm specifies switch sites on the standard diagram,
and Geometrically Constrained Tree Search supplies finite examples.
\end{abstract}

\section{The bounds}
Write \(B_p\) for the Artin braid group with generators
\(\sigma_1,\ldots,\sigma_{p-1}\), and let
\[
 b_p=\prod_{i=1}^{p-1}\sigma_i^{(-1)^{i+1}},
 \qquad \W(p,q)=\cl{b_p^q}.
\]
The product is read from left to right in increasing index. The
permutation of \(b_p\) is a \(p\)-cycle, so the closure is a knot
precisely when \(\gcd(p,q)=1\). We use the parameter range \(p\ge3,\ q\ge2\)
of Di Prisa and \c Savk \cite{ds}. Their Conjecture~S asks whether
\(u\le g_3\) throughout this range, with \(g_4=u=g_3\) only for the
figure-eight. Here \(u\) denotes ordinary unknotting number and \(g_3\)
Seifert genus. E.-K. Lee and S.-J. Lee proved \(u\le g_3\) for every
three-braid knot \cite{leelee}. Section~\ref{s:changes} proves the bound
on each standard weaving diagram for any strand count. The equality clause follows from the
surface estimates below. Their separate Problem~S asks for the smooth
slice genus \(g_4\), the least genus of a connected, orientable, smoothly
and properly embedded surface in \(B^4\) bounded by the knot.
For three strands, Baader, Lewark, Misev
and Tru\"ol classified closed three-braid knots whose \emph{topological}
four-genus equals their Seifert genus \cite{blmt}.

\begin{theorem}\label{t:main}
For every weaving knot in this range,
\[
\begin{array}{ll}
 g_4(\W(p,q))\le \min\{(p-1)/2,\,q-1\}, & p\ \text{odd},\\[2pt]
 \dfrac{q-1}{2}\le g_4(\W(p,q))\le
 \dfrac{q-1}{2}+\min\{(p-2)/2,\,q-1\}, & p\ \text{even}.
\end{array}
\]
For odd \(p\ge3\), \(g_4(\W(p,2))=1\) except at \(p=7\), where it is zero.
Also \(g_4(\W(3,q))=1\) for every even \(q\) coprime to three and
for \(q\in\{7,11,17,23\}\).
\end{theorem}

Brandenbursky and K\k{e}dra bounded the smooth four-ball genus of the
three-strand powers by four \cite[\S4.5]{bk}. Brandenbursky states
this bound explicitly for these knot closures \cite{brand}. Theorem~\ref{t:main}
replaces four by one throughout the knot subfamily. Nonsliceness for
even \(q\) was known \cite{lisca,brand}, and follows directly from
the determinant calculation below. For
the four odd parameters it follows from Sartori and from Aceto, Meier,
Miller, Miller, Park and Stipsicz \cite{sartori,aceto}. The knot
\(\W(3,5)=10_{123}\) is slice \cite[\S5.8]{ds}. For the remaining odd
three-strand parameters the upper bound reduces the determination of
\(g_4\) to the question of sliceness.
More generally, the boundedness criterion of Brandenbursky and
K\k{e}dra \cite[Cor.~1.6]{bk} already applies for each fixed odd
\(p\). The exponent sum of \(b_p\) is zero, and a disk half-turn
conjugates \(b_p\) to its inverse. The construction below gives an
explicit surface in the standard smooth four-ball and the stated
dependence on \(p\). Saurabh studies equivariant sliceness of odd-strand
weaving knots in rational homology balls \cite{saurabh}.

\section{A surface from two marked braid closures}
For a \(p\)-braid let \(\rho(\sigma_i)=\sigma_{p-i}\). Geometrically
\(\rho\) rotates a meridional disk by half a turn, with the punctures
placed symmetrically along a diameter.

\begin{lemma}\label{l:double}
Let \(p\) be odd, let \(X\) be any \(p\)-braid and put
\(Y=\rho(X^{-1})\). The closure of \(XY\) bounds a smooth oriented
surface of Euler characteristic \(2-p\) in \(B^4\). Every component
of this surface meets the boundary. If \(\cl{XY}\) is a knot, the
surface is connected and has genus \((p-1)/2\).
\end{lemma}

\begin{proof}
Place the braid in an unknotted solid torus about a vertical axis.
Put \(X\) in one angular half and \(Y\) in the other. A plane through
the axis, completed by the point at infinity, separates two balls.
On this sphere the braid meets the two meridional disks at positions
\(-r_i,+r_i\) along a line, with \(0<r_1<\cdots<r_p\). Join each
such pair by a semicircle on the sphere as in Figure~\ref{f:bands}.
The semicircles are disjoint. A narrow untwisted band along one
semicircle does oriented surgery on the two oppositely directed
strands piercing the sphere. It puts one return arc in each ball.
If we perform all \(p\) surgeries, the result is the split union
\(\cl X\sqcup\cl Y\). Indeed, the return arcs are parallel copies of
the usual braid closure arcs folded onto the separating sphere.
This is the braid-product saddle construction. For a related use on
the square of a braid see Baader and Ishikawa \cite[Fig.~2]{bi}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.69cm,line cap=round]
  \draw[gray!65] (-3.55,0)--(3.55,0);
  \foreach \i in {1,3}{
    \draw[teal!75!black,very thick] (-\i,0) arc[start angle=180,end angle=0,radius=\i];
  }
  \draw[gray,densely dashed] (-2,0) arc[start angle=180,end angle=0,radius=2];
  \foreach \i in {1,2,3}{
    \fill[white] (-\i,0) circle (3pt);
    \draw (-\i,0) circle (3pt);
    \fill (\i,0) circle (2.6pt);
    \node[below,font=\small] at (-\i,-.12) {\(-r_{\i}\)};
    \node[below,font=\small] at (\i,-.12) {\(r_{\i}\)};
  }
\end{tikzpicture}
\caption{The separating sphere for three strands. The solid semicircles
carry oriented bands. The dashed semicircle marks the return arc
left open on both sides. Open and filled points pierce the sphere in
opposite directions.}\label{f:bands}
\end{figure}

Perform just \(p-1\) surgeries, omitting \(j=(p+1)/2\). The separating
sphere now meets the link in two points. In each ball we see the
corresponding braid closure cut open on its \(j\)-th return arc.
Each resulting tangle consists of one proper arc and possibly some
closed components. The two tangles are mirror images with opposite
orientations as marked tangles. To see the marking, reflect the
closed braid parameter by \(\theta\mapsto-\theta\). This reflects
ambient space and reverses the direction of traversal. Restoring the
braid orientation gives the inverse word, and preserves the index of
each return arc. The disk half-turn for \(\rho\) then sends index \(i\)
to \(p+1-i\), fixing \(j\). Cutting a small trivial arc out of that
marked component therefore gives the required identification. Its
position on the component can be moved by isotopy.

Let \(T\subset B^3\) be the cut-open tangle on the first side.
In \(B^3\times[0,1]\), the surface \(T\times[0,1]\) is a disk from
the proper arc and one annulus for each circle of \(T\). Its boundary
in \(\partial(B^3\times[0,1])\) consists of the two marked tangles
just described, joined at their two endpoints. The orientations on
the two copies of \(B^3\) are opposite. Thus the product caps the
result of the surgeries and has Euler characteristic one. Gluing
the \(p-1\) saddle traces to this cap gives \(\chi=1-(p-1)=2-p\).
Every saddle attaches to the cylinder on the original boundary link.
Each component of the cap meets that trace, so every component of
the glued surface meets the original link. This proves the last
assertion even when \(\cl X\) has several components.
\end{proof}

\section{Applying the construction}
For odd \(p=2r+1\), the signs in one row satisfy
\(\rho(b_p^{-1})=b_p\) as words. In fact, if \(U\) consists of
the first \(r\) letters of \(b_p\), its remaining \(r\) letters
form \(V=\rho(U^{-1})\). For \(q=2k\) take \(X=b_p^k\).
For \(q=2k+1\) take \(X=b_p^k U\). In the second case
\(\rho(X^{-1})=V b_p^k\). In both cases,
\[
                  b_p^q=X\,\rho(X^{-1}).
\]
Lemma~\ref{l:double} proves the odd-strand upper bound. The word
identity applies for every \(q\), including a power whose closure
is a link. For example, for \(\W(3,7)\) the first half is
\(X=(\sigma_1\sigma_2^{-1})^3\sigma_1\). Its permutation is a
transposition, and its closure has two components. The cap consists of
a disk and an annulus. Adding the two bands gives the genus-one surface.

\paragraph{A bound from the number of rows.}
For \(p=2m+1\), write one row as \(b_p=AxyB\), where \(x\) and \(y\)
are the letters in columns \(m\) and \(m+1\). Then \(A\) and \(B\)
use columns strictly to the left and right of these two columns,
\(B=\rho(A^{-1})\), and \(y=\rho(x^{-1})\). Smooth \(x,y\) in the
first \(q-1\) rows and keep the last row intact. Since \(B\) commutes
with \(A\) and \(x\), the resulting braid is
\[
 (AB)^{q-1}AxyB=\alpha B^{q-1}yB,\qquad \alpha=A^q x .
\]
Conjugating by \(B^{q-1}\) gives
\(B^{-(q-1)}(\alpha B^{q-1}yB)B^{q-1}
=\alpha yB^q=\alpha\rho(\alpha^{-1})\).

Here the first factor uses strands \(1,\ldots,m+1\) and the second
uses \(m+1,\ldots,2m+1\). Their closed product is the connected sum
of the two braid closures along the marked strand \(m+1\), allowing
the closures to be links (Figure~\ref{f:sum}). Indeed, draw the two braid boxes side by
side, close the strands exclusive to each box on its own side, and
join the two remaining pairs of ends across the separating sphere.
Cutting at this sphere recovers the two closures opened at their
common strand. The reflection and half-turn in Lemma~\ref{l:double}
exchange the boxes and fix that strand. Thus the two cut tangles are
\(T\) and its oppositely oriented mirror. Their union bounds
\(T\times[0,1]\), with one disk and an annulus for each closed
component of \(T\). The cap has Euler characteristic one. Reattaching
the \(2(q-1)\) saddles gives characteristic \(1-2(q-1)\). Every
component meets the incoming link, so for a knot the resulting
surface is connected and has genus \(q-1\).
For example, for \(\W(5,2)\) the left braid is
\(\alpha=\sigma_1^2\sigma_2^{-1}\), a stabilization of the Hopf
link braid. The smoothed link has three components. Its cap is a
disk and an annulus, giving genus one after the two bands are attached.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.82cm,line cap=round]
  \draw[densely dashed,gray] (0,-1.55) -- (0,1.55);
  \draw (-2.8,-.5) rectangle (-.7,.5);
  \draw (.7,-.5) rectangle (2.8,.5);
  \node at (-1.75,0) {\(\alpha\)};
  \node at (1.75,0) {\(\rho(\alpha^{-1})\)};
  \draw[double] (-2.48,.5) .. controls (-2.48,1.48) and (-3.45,1.48) .. (-3.45,0)
    .. controls (-3.45,-1.48) and (-2.48,-1.48) .. (-2.48,-.5);
  \draw[double] (2.48,.5) .. controls (2.48,1.48) and (3.45,1.48) .. (3.45,0)
    .. controls (3.45,-1.48) and (2.48,-1.48) .. (2.48,-.5);
  \draw[teal!75!black,thick,rounded corners=5pt] (-1,.5) -- (-1,1.12)
    -- (1,1.12) -- (1,.5);
  \draw[teal!75!black,thick,rounded corners=5pt] (1,-.5) -- (1,-1.12)
    -- (-1,-1.12) -- (-1,-.5);
  \draw[teal!75!black,thick,->] (.35,1.12) -- (-.35,1.12);
  \draw[teal!75!black,thick,->] (-.35,-1.12) -- (.35,-1.12);
\end{tikzpicture}
\caption{The closed product after the middle-column smoothings. The
outer double lines denote the return bundles exclusive to each box.
Only the two arcs of the marked strand cross the separating sphere
(dashed). The right box is drawn with its braid direction upward.}
\label{f:sum}
\end{figure}

For even \(p\), coprimality makes \(q\) odd. Retain the last
letter \(\sigma_{p-1}^{\pm1}\) of the last row and smooth its
occurrence in every other row. The \(q-1\) oriented smoothings leave
a stabilization of \(b_{p-1}^q\). Removing a generator by an oriented
saddle and removing a Markov stabilization by isotopy are the standard
braid cobordism operations \cite{feller}. The two odd-strand
constructions give caps of Euler characteristics \(3-p\) and
\(1-2(q-1)\), respectively, for the resulting link. The \(q-1\)
saddles subtract \(q-1\) from either characteristic. Every cap
component meets the connected trace from the original knot, including
when \(\gcd(p-1,q)>1\). Taking the better genus gives the even-strand
upper bound in Theorem~\ref{t:main}.
The classical signature has absolute value \(q-1\) for even \(p\)
\cite[\S6.7]{ds}. The signature bound
\(\tfrac12|\sigma|\le g_4\) gives the other endpoint.
For fixed even \(p\), this determines the limiting slope
\(\lim_{\gcd(p,q)=1,\,q\to\infty}g_4(\W(p,q))/q=1/2\).

\paragraph{Exact genus for two rows.}
The row bound gives \(g_4(\W(p,2))\le1\) for every odd \(p\ge3\).
Dowdall, Mattman, Meek and Solis proved that the determinant is the
Pell number \(P_p\), with \(P_0=0,\ P_1=1,\ P_{n+2}=2P_{n+1}+P_n\)
\cite[Thm.~2]{dmms}. A slice knot has square determinant by Fox--Milnor
\cite{fm}. To see which \(P_p\) can be square, write
\((1+\sqrt2)^p=a_p+P_p\sqrt2\). For odd \(p\) the norm is \(-1\).
If \(P_p=b^2\), then \(a_p^2+1=2b^4\). Ljunggren's theorem gives
the positive solutions \((a_p,b)=(1,1),(239,13)\)
\cite{ljunggren,steiner}. Since \(P_1=1,\ P_7=169\) and the positive
Pell numbers are strictly increasing, only \(p=7\) remains in our
range. The identification \(\W(7,2)=12_{a477}\) is recorded in
\cite[Table~1]{ds}. A symmetric union presentation of this ribbon
knot appears in \cite[Fig.~5]{el}. This supplies the zero case.
Brod's two-row result concerns H-sliceness in definite four-manifolds
\cite[Lem.~B.6]{brod}. Her determinant formula also implies
nonsliceness in \(B^4\) for odd \(p\ge3,\ p\ne7\), and even
\(q\ge4\) coprime to \(p\) \cite[Thm.~B.4]{brod}.

For three strands it remains to decide when the upper bound one is
attained. The determinant is \(L_{2q}-2\), where \(L_j\) is the Lucas
sequence \(L_0=2,\ L_1=1,\ L_{j+2}=L_{j+1}+L_j\)
\cite{alsukaiti,ds}. For even \(q\) this is \(L_q^2-4\). Since
\(L_q\ge3\), it lies strictly between \((L_q-1)^2\) and \(L_q^2\).
The Fox--Milnor condition makes the determinant of every slice knot
a square \cite{fm}. This proves equality for even \(q\). The four odd
values follow from the nonsliceness results cited above and complete
the proof of Theorem~\ref{t:main}.

\begin{corollary}\label{c:equality}
In the knot parameter range \(p\ge3,\ q\ge2\), the figure-eight
\(\W(3,2)\) is the only weaving knot with \(g_4=g_3\). In this case
\(g_4=u=g_3=1\).
\end{corollary}
\begin{proof}
The Seifert genus is \(g_3=(p-1)(q-1)/2\) \cite[Thm.~E]{ds}.
For \(q>2\) the odd-strand bound is strictly smaller. For even \(p\)
subtracting the upper estimate \((p+q-3)/2\) from \(g_3\)
already gives \((p-2)(q-2)/2>0\).
For \(q=2\) and odd \(p\ge5\), the row bound gives
\(g_4\le1<(p-1)/2=g_3\).
For \((p,q)=(3,2)\) one crossing change unknots the figure-eight.
\end{proof}
Corollary~\ref{c:equality} proves the equality clause in Conjecture~S.
We now establish the unknotting-number clause on the standard diagram.

\section{Unknotting the standard diagram}\label{s:changes}
The \emph{shadow} \(S_{p,q}\) is the plane diagram of \(b_p^q\) with
all overpasses and underpasses forgotten. For a signing \(D\) of that
shadow let \(u(D)\) be the fewest crossings of \(D\) whose simultaneous
switch unknots it. We have \(u(K)\le u(D)\) for the knot \(K\) it represents.

\begin{theorem}\label{t:switch}
For coprime \(p,q\ge2\),
\[
   \max_{D\text{ signing of }S_{p,q}} u(D)=\frac{(p-1)(q-1)}2 .
\]
In particular \(u(\W(p,q))\le g_3(\W(p,q))\). Together with
Corollary~\ref{c:equality}, this proves Conjecture~S of \cite{ds}.
\end{theorem}

\begin{proof}[Proof from Hanaki's theorem]
The trivializing number \(\operatorname{tr}(S)\) of a shadow is the
least number of crossing choices one can prescribe so that every
completion is an unknot. Reflecting all prescribed choices gives a
second such prescription. On any signing the two Hamming distances
on the prescribed sites sum to \(\operatorname{tr}(S)\). Thus
\(u(D)\le\operatorname{tr}(S)/2\), as in \cite{henrich}.
The all-positive signing of \(S_{p,q}\) is a positive braid diagram
of \(T(p,q)\). Hanaki's diagram-level theorem gives
\(\operatorname{tr}(S_{p,q})=2u(T(p,q))\)
\cite[Thm.~6]{hanaki}. The torus-knot unknotting number is
\((p-1)(q-1)/2\) \cite{km}. This proves the upper bound. The same
positive signing attains it since \(u(D)\ge u(T(p,q))\). The formula
for the Seifert genus of the weaving signing was given above.
\end{proof}

This argument applies a published result to the named conjecture.
We next give a weave-specific construction of the switch sites. Earlier
constructions include minimal crossing sets for the positive torus
signing \cite{siwach}, a bound for quasitoric three-braids \cite{prabhakar},
and warping-degree bounds for subfamilies of weaving knots \cite{sgj}.

\subsection*{A formula for the freely signed crossings}
On a parametrizing circle put two marks for the two visits to each
crossing, joining them by a chord. Two chords intersect in their
interiors exactly when their visits alternate. The chord characterization
of trivializing sets permits all sites in a pairwise nonintersecting
collection to retain their given signs \cite[Thm.~13]{hanaki},
\cite[Lem.~3.7]{henrich}. We give the set and then the switches.

Number the rows \(t=0,\ldots,q-1\) and columns \(i=1,\ldots,p-1\),
writing \((t,i)\) for the letter \(\sigma_i^{\pm1}\) in row \(t\).
Define \(F(p,q)\) recursively. Coordinates in a smaller rectangle keep
their row and column numbers in the original rectangle.
\begin{align*}
 F(1,q)&=\varnothing, &
 F(p,1)&=\{(0,i):1\le i<p\},\\
 F(p,q)&=F(p,q-p) && (q>p>1),\\
 F(p,q)&=F(p-q,q)\ \cup\ \{(t,p-q):0\le t<q\}
                                      &&(p>q>1).
\end{align*}

\begin{lemma}\label{l:free}
For coprime \(p,q\), \(F(p,q)\) has \(p-1\) sites and their chords
are pairwise nonintersecting.
\end{lemma}
\begin{proof}
Follow the strand that starts a row \(t\) in the leftmost position.
It sweeps through the row from left to right, then moves one position
back to the left in each subsequent row. Its successive visits are
the two lists
\[
 A_t=((t,i))_{i=1}^{p-1},\qquad
 B_t=((t+j,p-j))_{j=1}^{p-1},
\]
where row indices are reduced modulo \(q\). The next lists are
\(A_{t+p},B_{t+p}\). Coprimality makes this a single circuit.
For \(q=1\) the return list reverses the outward list, so all its
chords are nested. For \(p=1\) there are no crossings.

If \(q>p\), delete the last \(p\) rows. Their braid permutation is the
identity, so deleting them and joining corresponding ends preserves the
cyclic order of all visits to retained crossings. We may import the
chords from \(S_{p,q-p}\).

If \(p>q\), put \(m=p-q\). Both visits to \((t,m)\) occur in the
single consecutive block \(A_t B_t\), the second at \(j=q\).
The arc of the parametrizing circle between these two visits inside
this block contains only sites in columns \(i\ge m\). These arcs for
different \(t\) are disjoint, and none contains an endpoint from a
column \(i<m\). After deleting columns \(i\ge m\), the entries left
in \(A_t\) are its first \(m-1\), and the entries left in \(B_t\)
have \(j=q+j'\), \(1\le j'<m\). They are precisely
\((t+j',m-j')\) modulo \(q\). The next block starts at
\(t+p\equiv t+m\pmod q\). Thus the surviving word is that of
\(S_{m,q}\). We have added \(q\) disjoint chords to the \(m-1\)
from that word, giving \(p-1\). Both reductions decrease \(p+q\).
\end{proof}

\paragraph{Turning the chords into switches.}
Use the exterior-chord construction of Henrich and collaborators
\cite[Lem.~3.7]{henrich}. Choose a chord in \(F\) with consecutive
endpoints among the remaining marked endpoints. Traverse the lobe
between these endpoints in the direction with empty marked interior.
At every other crossing met by this lobe, prescribe the first visit
on the lobe to pass over. This puts the lobe above its complement
and makes its self-crossings descending. It contracts to a kink,
whose crossing can have either sign. Reflecting all the prescriptions
on the lobe works as well. Choose whichever prescription costs fewer
switches, delete both occurrences of every touched site, and repeat.
After the marked chords are exhausted, use the cheaper of the descending
and ascending prescriptions on the rest. The algorithm acts on disjoint
sets of sites and never switches a marked crossing. Its cost is at most
\(\big((p-1)q-(p-1)\big)/2\). This proves the switch bound constructively
for every signing, without an endpoint-recognition oracle.

\paragraph{What the search found.}
We gave Liu's Geometrically Constrained Tree Search (GCTS) \cite{gcts}
the chord diagram and \(p-1\) ordered slots. A placement chooses a site
for one slot. Repeated sites, out-of-order sites and interleaving chords
are incompatible. The search received the chord criterion as input.
It searched for the sites without the Euclidean recurrence or training
examples. The lobe algorithm then converted each successful placement
into crossing changes.

On \(W(7,5)\), number sites by \(6t+i-1\). At seed \(17\) the search
visited nine nodes including two dead ends and found free sites
\(\{4,10,12,17,21,28\}\). The resulting eleven switches were
\[
      \{2,6,8,11,15,18,19,22,25,27,29\}.
\]
The recurrence gives the free column \(i=2\) and the site \((0,1)\).
Its switch set, shown in Figure~\ref{f:switches}, is
\[
                 \{3,5,6,14,16,18,23,26\}.
\]
Both lists unknot the original thirty-crossing diagram. The theorem
allows twelve. GCTS found certificates on all fourteen test diagrams.
Regina \cite{regina} independently checked the endpoints for both constructions on
all fourteen. The recurrence and switch-budget checks also passed on
all \(584\) ordered coprime pairs \(2\le p,q\le32\).
The ancillary files contain the switch lists and their Regina endpoint
checker. A second checker resolves the middle columns on 27 sample
diagrams, compares the resulting signed diagrams with the factored
braids, and checks ten two-row determinants. The \href{https://github.com/liuyao12/geometric-tree-search/blob/ac718949ecdbdd89a9e0a8686a258e96566cadcc/research/knot-classifier/learned-reidemeister/weaving-moves-verification.zip}{archived verification package}
also contains the generator and planar move transcripts. The
\href{https://liuyao12.github.io/geometric-tree-search/research/knot-classifier/manuscripts.html\#slice-genus}{witness page}
replays both constructions.
The switch certificates verify these finite instances. The construction
in Lemma~\ref{l:free} supplies the freely signed sites for every coprime pair.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.58cm,y=.45cm]
\foreach \x in {0,...,5} {
  \node[font=\small] at (\x,1) {\(\the\numexpr\x+1\relax\)};
  \foreach \y in {0,...,4} \fill[black!35] (\x,-\y) circle (1pt);
}
\foreach \y in {0,...,4} {
  \node[font=\small] at (-1,-\y) {\(\y\)};
  \draw[teal!80!black,thick] (1,-\y) circle (3.2pt);
}
\draw[teal!80!black,thick] (0,0) circle (3.2pt);
\foreach \s in {3,5,6,14,16,18,23,26} {
  \pgfmathtruncatemacro{\xx}{mod(\s,6)}
  \pgfmathtruncatemacro{\yy}{int(\s/6)}
  \node at (\xx,-\yy) {\(\times\)};
}
\end{tikzpicture}
\caption{The Euclidean prescription for \(W(7,5)\). Rows \(t\) run
down and columns \(i\) across. Circles mark the six freely signed
sites. Switch the eight crosses and leave each other sign as drawn.}
\label{f:switches}
\end{figure}

\paragraph{Scope and open cases.}
The smooth slice genus of \(W(3,q)\) for odd \(q\) is zero or one,
so its determination reduces to sliceness. For even \(p\) the gap
between our bounds is at most \((p-2)/2\), uniformly in \(q\).
The exact ordinary unknotting numbers in Problem T of \cite{ds}
remain a separate question. Our \href{\paperweb/weaving-paper.pdf}{companion
paper} treats the minimum over all closed three-braid drawings.

\end{document}